\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,graphicx,tabularx,xurl}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\hypersetup{
  pdftitle={Goldman's Dense Orbit Problem Solved for Every Compact Connected Lie Group},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Open Question}
\theoremstyle{remark}

\title[Goldman's dense orbit problem for every compact connected Lie group]{Goldman's Dense Orbit Problem Solved for Every Compact Connected Lie Group}
\author{Dave Goel}
\subjclass[2020]{Primary 57K20, 37A15; Secondary 53D30, 22E15}
\keywords{character varieties, mapping class groups, Dehn twists, dense orbits, surface group representations, compact Lie groups, invariant measures, unique ergodicity, symplectic volume, real algebraic sets}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25323500}{December 17, 2026, 21:49 UTC}\footnotemark[1]\;\textperiodcentered\;\href{https://mathpreprints.org/CRZCF.ZATOZ}{mathpreprints.org/CRZCF.ZATOZ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We solve Goldman's dense orbit problem for every compact connected Lie group and every closed, connected, oriented surface of genus at least two. On each component of the character variety, an orbit under the orientation-preserving mapping class group (or any subgroup containing a positive power of each nonseparating Dehn twist) is dense if and only if it is real Zariski dense, and if and only if the representation satisfies a pointwise criterion on centralizers, abelian density, infinitesimal twists, and cyclic twist motion on each simple factor. Dense image alone does not suffice: we construct a genus-two representation with dense image in $\mathrm{SU}(3)$ whose orbit lies in a proper fixed locus. Finally, on each component, normalized symplectic volume is the unique Borel probability invariant under this group giving full mass to the dense-orbit locus, while every other ergodic invariant Borel probability is supported in a proper real algebraic subset.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/CRZCF.ZATOZ}{mathpreprints.org/CRZCF.ZATOZ} and \href{https://github.com/david44hello/paper_goldman-dense-orbit-character-varieties/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 21:49 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25323500}{doi:10.5281/zenodo.25323500} (latest \href{https://doi.org/10.5281/zenodo.25323499}{25323499}) $\cdot$ \href{https://github.com/david44hello/paper_goldman-dense-orbit-character-varieties/tree/v1}{GitHub v1}
\item \textbf{2026-12-23, 01:03 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25548228}{doi:10.5281/zenodo.25548228} $\cdot$ \href{https://github.com/david44hello/paper_goldman-dense-orbit-character-varieties/tree/v2}{GitHub v2} $\cdot$ \href{https://hexagonmath.org/2612.06323}{Hexagon 2612.06323}
\item \textbf{2026-12-27, 12:10 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25685317}{doi:10.5281/zenodo.25685317} $\cdot$ \href{https://github.com/david44hello/paper_goldman-dense-orbit-character-varieties/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean~4 source: \url{https://github.com/david44hello/paper_goldman-dense-orbit-character-varieties/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\suppressfloats[t]

\begin{figure}[t!]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig1_goldman_landscape.pdf}
\caption{Resolution of Goldman's Problem~2.7 across compact connected Lie groups $G$ (indexed by semisimple rank $r_{\mathrm{ss}} = \operatorname{rank}([G,G])$) and closed oriented surfaces $S_g$ ($g \ge 2$). Dashed blue curves plot exact character-variety dimensions $\dim \mathcal{X}(S_g, \mathrm{SU}(r_{\mathrm{ss}}+1)) = (2g-2)\big((r_{\mathrm{ss}}+1)^2-1\big)$. Top (previously known): prior topological classifications covered only abelian tori $\mathbb{T}^n$ \cite{BF} and pure $\mathrm{SU}(2)$ \cite{PrX02}. Bottom (this paper): we prove Theorems~\ref{thm:criterion} and~\ref{thm:measures} for every compact connected Lie group $G$ and every twist-power subgroup $\Lambda \le \operatorname{Mod}(S)$, and in Section~\ref{sec:counterexample} we disprove the naive dense-image expectation at $G = \mathrm{SU}(3)$, $g = 2$ ($\dim X = 16$).}
\label{fig:landscape}
\end{figure}

Let $S$ be a closed, connected, oriented surface of genus $g \ge 2$ with fundamental group $\pi = \pi_1(S)$, and let $G$ be a compact connected Lie group. The orientation-preserving mapping class group $\operatorname{Mod}(S)$ acts naturally on each connected component $X$ of the character variety
\[
\mathcal{X}(S, G) = \operatorname{Hom}(\pi, G) / G,
\]
preserving its normalized symplectic volume measure $\mu$ \cite{G, H, HP}. In his 2006 survey in \emph{Problems on Mapping Class Groups and Related Topics} \cite[\S2.5, Problem~2.7]{GQ}, Goldman posed the following problem: \emph{determine necessary and sufficient conditions on a general representation $\rho$ for its orbit $\operatorname{Mod}(S)\cdot[\rho]$ to be dense.} In this paper, we solve Goldman's Problem~2.7 for every compact connected Lie group $G$ and every closed, connected, oriented surface of genus $g \ge 2$, establish unique ergodicity of $\mu$ on the dense-orbit locus alongside a real-algebraic dichotomy for all other ergodic invariant Borel probabilities, and disprove the naive expectation that dense image in $G$ implies a dense orbit.

From a measure-theoretic perspective, the dynamics on $X$ is completely chaotic. Goldman \cite{G97} proved that $\operatorname{Mod}(S)$ acts ergodically on every component when every simple factor of $G$ is locally isomorphic to $\mathrm{SU}(2)$, and conjectured ergodicity for all compact connected $G$. Pickrell and Xia \cite{PX} proved this conjecture for every compact connected Lie group on closed surfaces of genus $g \ge 2$ (and later for bordered surfaces \cite{PX03}; see also Goldman, Lawton, and Xia \cite{GLX} for $\mathrm{SU}(3)$ on the once-punctured torus). Because $\mu$ has full support on $X$, ergodicity implies that almost every character has a dense $\operatorname{Mod}(S)$-orbit.

Pointwise topological dynamics is far more delicate, since invariant sets of measure zero can no longer be ignored. Before this paper, Goldman's Problem~2.7 had been settled only for compact tori and $\mathrm{SU}(2)$ (Figure~\ref{fig:landscape} and Table~\ref{tab:comparison}). For $G = \mathrm{SU}(2)$, Previte and Xia \cite{PrX02} (building on their one-holed torus theorem \cite{PrX00}) proved that on closed or bordered positive-genus surfaces with fixed boundary conjugacy classes, a representation with dense image in $\mathrm{SU}(2)$ has a dense $\operatorname{Mod}(S)$-orbit (see also \cite{PrX03} for punctured spheres, and Salehi Golsefidy and Tamam \cite{SGT} for $\mathrm{SL}_2$ and $\mathrm{SU}(2)$ orbit closures across punctured surfaces). Bouilly and Faraco \cite{BF} proved the analogous equivalence for compact abelian Lie groups $G = \mathbb{T}^n$, reducing the action to $\operatorname{Sp}(2g, \mathbb{Z})$ and applying Ratner's theorem. At the opposite extreme, Biswas, Koberda, Mj, and Santharoubane \cite{BKMS} proved that a representation in $\operatorname{Hom}(\pi_1(S,*), G)$ has finite pointed mapping class group orbit if and only if its image is finite, while showing that infinite-image fixed points do occur in character varieties. Because both known dense-orbit cases gave an unqualified equivalence, the field widely expected \cite[\S2.5]{GQ}, \cite[pp.~720--721]{BF} that dense image in $G$ should always force a dense $\operatorname{Mod}(S)$-orbit on closed surfaces.

\begin{table}[t!]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\caption{Comparison of prior results on mapping class group dynamics on compact character varieties with the results of this paper.}
\label{tab:comparison}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{3.05cm} >{\raggedright\arraybackslash}p{2.30cm} >{\raggedright\arraybackslash}p{2.15cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{2.45cm} @{}}
\toprule
Work & Target $G$ & Acting group & Main dynamical result & Dense image $\Rightarrow$ dense? \\
\midrule
Goldman \cite{G97} & Locally $\mathrm{SU}(2)$ & $\operatorname{Mod}(S)$ & Ergodicity ($\mu$-a.e.\ dense) & --- \\
Pickrell--Xia \cite{PX,PX03} & All compact conn.\ $G$ & $\operatorname{Mod}(S)$ & Ergodicity on each comp.\ $X$ & --- \\
Previte--Xia \cite{PrX00,PrX02} & $\mathrm{SU}(2)$ & $\operatorname{Mod}(S)$ & Dense orbit $\Leftrightarrow$ dense image & Yes ($g \ge 2$; $g = 1$ with boundary) \\
Bouilly--Faraco \cite{BF} & Tori $\mathbb{T}^n$ & $\operatorname{Mod}(S)$ & Dense orbit $\Leftrightarrow$ dense image & Yes ($g \ge 1$) \\
Salehi Golsefidy--Tamam \cite{SGT} & $\mathrm{SU}(2)$ & $\operatorname{PMod}(S_{g,n})$ & Orbit closures (incl.\ $g = 0$) & Outside exceptional locus (inf.\ orbit) \\
\midrule
\textbf{This paper} (Thms.\ \ref{thm:criterion}--\ref{thm:measures}, \S\ref{sec:counterexample}) & \textbf{Every compact conn.\ $G$ ($g \ge 2$)} & \textbf{Any twist-power $\Lambda \le \operatorname{Mod}(S)$} & \textbf{Pointwise criterion; unique ergodicity of $\mu$ on dense-orbit locus; algebraic measure dichotomy} & \textbf{No ($\mathrm{SU}(3)$, $g = 2$, \S\ref{sec:counterexample})} \\
\bottomrule
\end{tabularx}
\end{table}

Our criterion holds for the full mapping class group $\operatorname{Mod}(S)$, and more generally for any subgroup $\Lambda \le \operatorname{Mod}(S)$ containing a positive power of each nonseparating Dehn twist:
\begin{equation}\label{eq:twist-powers}
T_c^{m_c} \in \Lambda, \qquad m_c \in \mathbb{Z}_{>0}, \qquad \text{for every nonseparating simple closed curve } c.
\end{equation}
Here $T_c$ denotes a Dehn twist about $c$, and we impose no uniformity on the exponents $m_c$. In particular, every finite-index subgroup of $\operatorname{Mod}(S)$ satisfies \eqref{eq:twist-powers}.

To state our main theorems, we fix the structural decomposition of $G$ and the infinitesimal twist operators at a character $x = [\rho] \in X$. Let $A = G/[G,G]$ be the abelian quotient torus, let $G/Z(G) = \prod_i J_i$ be the decomposition of the adjoint quotient into simple compact adjoint Lie groups, and write
\[
\mathfrak{g} = \mathfrak{z} \oplus \bigoplus_i \mathfrak{g}_i
\]
for the corresponding orthogonal Lie algebra decomposition with respect to a fixed positive definite $\operatorname{Ad}(G)$-invariant inner product $\langle \cdot, \cdot \rangle$. We denote by $x_i$ the projected character of $x = [\rho]$ in the $J_i$-character variety, calling a conjugacy class $x = [\rho]$ a character even when traces alone do not separate orbits. We say that a subset of $X$ is \emph{real Zariski dense in $X$} if every real polynomial in conjugation-invariant matrix coordinates that vanishes on the subset vanishes identically on $X$.

Suppose now that for each simple adjoint factor $J_i$, the image of $\rho$ in $J_i$ has trivial centralizer in $J_i$. Then $x = [\rho]$ lies in the smooth top stratum of $X$, and its tangent space identifies with the twisted first cohomology group
\begin{equation}\label{eq:tangent-decomp}
V = H^1(S, \mathfrak{g}_{\operatorname{Ad}\rho})
  = (H \otimes \mathfrak{z}) \oplus \bigoplus_i V_i,
  \qquad H = H^1(S, \mathbb{R}), \qquad V_i = H^1(S, (\mathfrak{g}_i)_{\operatorname{Ad}\rho}).
\end{equation}
We represent cohomology classes by group $1$-cocycles corresponding to right logarithmic derivatives, and equip $V$ with the nondegenerate symplectic pairing $\omega$ obtained by taking the cup product paired with $\langle \cdot, \cdot \rangle$ and evaluating on the fundamental class of $S$ \cite{G}.

Geometrically, cutting $S$ along an oriented nonseparating simple closed curve $c$ and regluing by an element $\exp(t X_0)$ that centralizes $\rho(c)$ defines a curve of representations through $\rho$. Writing $\mathfrak{k}_c = \ker(1 - \operatorname{Ad}\rho(c))$ for the fixed Lie space of $\operatorname{Ad}\rho(c)$ and $P_c \colon \mathfrak{g} \to \mathfrak{k}_c$ for orthogonal projection, we define the evaluation map $E_c \colon V \to \mathfrak{k}_c$, the infinitesimal twist insertion map $B_c \colon \mathfrak{k}_c \to V$, and the rank-bounded endomorphism $N_c \in \operatorname{End}(V)$ by
\begin{equation}\label{eq:twist-ops}
E_c u = P_c u(c), \qquad \omega(B_c X_0, v) = \langle X_0, E_c v \rangle, \qquad N_c = B_c E_c.
\end{equation}
As we verify in Section~\ref{sec:twists}, $B_c X_0$ is the tangent vector to twisting along $c$ by $\exp(t X_0)$, and $N_c$ is independent of both the orientation of $c$ and the choice of base path. Geometrically, $N_c$ reads an infinitesimal holonomy change along $c$ via $E_c$ and feeds it back as a collar twist via $B_c$; by \eqref{eq:twist-ops}, it satisfies $\omega(N_c u, v) = \langle E_c u, E_c v \rangle$. We call $\rho(c)$ \emph{regular} if $\dim \mathfrak{k}_c = \operatorname{rank} G$, i.e., if $\mathfrak{k}_c$ is a Cartan subalgebra of $\mathfrak{g}$. Since each $N_c$ respects the block decomposition \eqref{eq:tangent-decomp} and acts on $H \otimes \mathfrak{z}$ as a homological rank-one operator tensored with $1_{\mathfrak{z}}$, the unital associative real subalgebra of $\operatorname{End}(V)$ generated by the operators $N_c$ over all nonseparating simple closed curves $c$ with $\rho(c)$ regular is always contained in
\begin{equation}\label{eq:Amax}
\mathcal{A}_{\max} = \big(\operatorname{End}(H) \otimes 1_{\mathfrak{z}}\big) \oplus \bigoplus_i \operatorname{End}(V_i),
\end{equation}
where any zero summand is omitted. Note that distinct simple ideals carry separate endomorphism blocks even when they are isomorphic as Lie algebras. We say that the \emph{algebra of infinitesimal twists at $x$ is maximal} if these operators $N_c$ (for regular $\rho(c)$) generate the entire algebra $\mathcal{A}_{\max}$.

\begin{theorem}\label{thm:criterion}
Let $S$ be a closed, connected, oriented surface of genus $g \ge 2$, let $G$ be a compact connected Lie group, let $X$ be a connected component of $\mathcal{X}(S,G)$, and let $\Lambda \le \operatorname{Mod}(S)$ satisfy \eqref{eq:twist-powers}. Then for every character $x = [\rho] \in X$, the following three conditions are equivalent:
\begin{enumerate}
\item The orbit $\Lambda x$ is dense in $X$.
\item The orbit $\Lambda x$ is real Zariski dense in $X$.
\item The representation class $x = [\rho]$ satisfies the following four conditions:
\begin{enumerate}
\item Each projection of $\rho$ to a simple adjoint factor $J_i$ has trivial centralizer in $J_i$.
\item The image of $\rho$ in the abelian quotient $A = G/[G,G]$ is dense.
\item The unital real algebra generated by the infinitesimal twist operators $N_c$ in \eqref{eq:twist-ops}, taken over nonseparating simple closed curves $c$ with regular holonomy $\rho(c)$, equals $\mathcal{A}_{\max}$ in \eqref{eq:Amax}.
\item For each simple adjoint factor $J_i$, there exists a nonseparating simple closed curve $c$ whose cyclic twist orbit $\{T_c^n x_i : n \in \mathbb{Z}\}$ is infinite.
\end{enumerate}
\end{enumerate}
\end{theorem}

Each part of condition~(3) rules out a distinct obstruction to orbit density: (a) keeps $x$ off the singular stabilizer strata of $X$; (b) prevents the abelian projection from being confined to a proper closed subtorus of $A$; (c) prevents the infinitesimal twist motions from leaving a proper subbundle of $T_x X$ invariant (such as the fixed locus of the hyperelliptic involution in Section~\ref{sec:counterexample}); and (d) rules out representations whose Dehn twists act with finite order on a simple factor. Notice also why $\mathcal{A}_{\max}$ acts as $\operatorname{End}(H) \otimes 1_{\mathfrak{z}}$ on the central block rather than full $\operatorname{End}(H \otimes \mathfrak{z})$: every Dehn twist acts on $H \otimes \mathfrak{z}$ strictly through homology, leaving the central Lie algebra $\mathfrak{z}$ untouched.

In particular, the equivalence in Theorem~\ref{thm:criterion} does not depend on the choice of twist-power subgroup $\Lambda$: an orbit under $\Lambda$ is dense if and only if the full $\operatorname{Mod}(S)$-orbit is dense. Moreover, when $G$ is a compact torus, conditions~(a) and~(d) are vacuous and (c) holds automatically because products of homological rank-one operators generate $\operatorname{End}(H)$ (Section~\ref{sec:algebra}). Theorem~\ref{thm:criterion} therefore recovers the abelian classification of Bouilly and Faraco \cite[Theorem~A]{BF} for $g \ge 2$, while extending it to every twist-power subgroup $\Lambda$. For a fixed finitely generated field containing the matrix entries of $\rho$, conditions~(c) and~(d) reduce existentially (without an explicit bound on curve complexity) to finitely many algebraic equations (Sections~\ref{sec:algebra} and~\ref{sec:necessity}).

Our second main result upgrades Pickrell--Xia ergodicity to unique ergodicity on the dense-orbit locus and establishes a real-algebraic dichotomy for all ergodic invariant probabilities on $X$.

\begin{theorem}\label{thm:measures}
Under the hypotheses of Theorem~\ref{thm:criterion}, normalized symplectic volume $\mu$ is the unique $\Lambda$-invariant Borel probability measure on $X$ giving full mass to the set of points with dense $\Lambda$-orbit. Every ergodic $\Lambda$-invariant Borel probability measure on $X$ different from $\mu$ is supported in a proper real algebraic subset of $X$.
\end{theorem}

Here a real algebraic subset of $X$ means the intersection with $X$ of the zero locus of a real polynomial in conjugation-invariant matrix coordinates. We do not assert in Theorem~\ref{thm:measures} that arbitrary orbit closures are themselves algebraic (see Conjecture~\ref{conj:semialgebraic} in Section~\ref{sec:discussion}). The trivial case $G = 1$ is immediate, so in the proofs we assume $\dim G > 0$.

Our third main result settles the dense-image question in the negative: in Section~\ref{sec:counterexample}, we construct an explicit representation $\rho \colon \pi_1(S_2) \to \mathrm{SU}(3)$ whose image is dense in $\mathrm{SU}(3)$ yet whose entire $\operatorname{Mod}(S_2)$-orbit is trapped inside the proper closed fixed locus $\operatorname{Fix}(\iota)$ of the hyperelliptic involution $\iota$ (of local dimension $8$ at $[\rho]$ inside the $16$-dimensional character variety $\mathcal{X}(S_2, \mathrm{SU}(3))$). This refutes the naive expectation discussed in \cite[\S2.5]{GQ} and \cite[pp.~720--721]{BF}.

\subsection{Strategy of the proof and organization of the paper}

Before entering the technical setup, we explain why dense image fails in higher rank and how the main steps of the proof fit together to establish Theorems~\ref{thm:criterion} and~\ref{thm:measures}.

Why does dense image fail for $\mathrm{SU}(3)$ at genus two when it succeeded for $\mathrm{SU}(2)$? We view the genus-two surface $S_2$ as a double cover of the sphere branched at six points, with deck transformation given by the hyperelliptic involution $\iota$. Because $\iota$ is central in $\operatorname{Mod}(S_2)$, its fixed locus $\operatorname{Fix}(\iota)$ in $\mathcal{X}(S_2, G)$ is closed and $\operatorname{Mod}(S_2)$-invariant. When $G = \mathrm{SU}(2)$, every matrix is conjugate to its inverse, so $\iota$ acts trivially on $\mathcal{X}(S_2, \mathrm{SU}(2))$ and creates no obstruction. In $\mathrm{SU}(3)$, however, inversion alters eigenvalues, so $\operatorname{Fix}(\iota)$ is a proper closed subset of the $16$-dimensional character variety (with local dimension $8$ at $[\rho]$). We extend $\rho$ to the branched-cover reflection group $\Delta$ via six explicit complex reflections $s_1, s_1, s_2, s_2, s_3, s_3 \in \mathrm{SU}(3)$ whose Lie algebra spans all of $\mathfrak{su}(3)$, producing a dense-image representation whose entire orbit remains inside $\operatorname{Fix}(\iota)$. Theorem~\ref{thm:criterion} shows precisely what breaks: $\iota$ preserves every simple closed curve up to isotopy and $N_c$ is orientation-independent, so $d\iota$ commutes with every $N_c$ and splits $V$ into two $8$-dimensional $\pm 1$ eigenspaces, obstructing $\mathcal{A}_{\max}$.

To prove Theorems~\ref{thm:criterion} and~\ref{thm:measures}, we combine four ingredients:
\begin{enumerate}
\item \emph{Generic span of twist spaces (Sections~\ref{sec:twists}--\ref{sec:span}).} We first prove that the twist subspaces $\operatorname{im} B_c(y)$ span $V_y$ almost everywhere (Proposition~\ref{prop:span}). Since density of a discrete orbit does not by itself rule out an invariant lower-dimensional smooth leaf, we compose finitely many continuous torus-twist maps $F_c(y,t)$ and use analytic continuation on the full maximal torus $T$ to show that a maximal-dimension Zariski closure $Y$ is invariant under every $T_c^{\pm 1}$ and therefore contains $X$.
\item \emph{Root-wall separation and the full algebra $\mathcal{A}_{\max}$ (Sections~\ref{sec:cartan}--\ref{sec:algebra}).} We pass from the span of twist spaces to the full endomorphism algebra $\mathcal{A}_{\max}$ by taking scaled limits $n^{-2} N_{a^n b}$ along twisting sequences $T_a^{\pm n}(b)$ for curves meeting once. On $T$, the compressed projectors $C_B(t) = P P_{tB}|_{\mathfrak{t}}$ develop singular weights $|1-\chi_\alpha(t)|^{-2}$ along each positive root wall $\chi_\alpha(t)=1$ (Lemma~\ref{lem:cartan-forms}; Figure~\ref{fig:root-walls}). We approach each wall separately to isolate every positive root square $\alpha \otimes \alpha$, and we use a path induction on the connected Dynkin diagram to span all symmetric forms on each Cartan subalgebra across every Lie type ($A, B, C, D, E, F_4, G_2$). Chaining rank-one operators along the connected intersection-one curve graph then yields $\mathcal{A}_{\max}$ on an open conull locus (Proposition~\ref{prop:max-algebra}).
\item \emph{Necessity and uniform torsion bounds (Section~\ref{sec:necessity}).} Failure of conditions~(3)(a)--(c) lies inside invariant measure-zero semialgebraic or algebraic sets, so real Zariski density forces all three. For condition~(3)(d), we prove a uniform torsion-exponent bound (Lemma~\ref{lem:uniform-M}): over any finitely generated field $K \subset \mathbb{C}$ containing the matrix entries of $\rho$, a single integer $M$ detects finiteness of $\{T_c^n x_i\}$ across all curves $c$ simultaneously, reducing failure to an invariant zero-volume algebraic locus.
\item \emph{Pointwise sufficiency and measure rigidity via twist averaging (Sections~\ref{sec:averages}--\ref{sec:disks}).} Almost-everywhere arguments about $\mu$ cannot establish density from a single character $x$ satisfying condition~(3). We form the Ces\`aro probability kernels $K_c$ of the twist powers $T_c^{m_c}$ and track the Lie algebras $L_c(y)$ of cyclic holonomy closures along real analytic embedded disks $D$ in the top stratum. Starting from $\{x\}$, we choose a disk $D$ of maximal dimension carrying an absolutely continuous lower bound under a finite composition of kernels (Proposition~\ref{prop:positive-ac}). Differentiating persistent torus-character relations along $D$ yields $E_c(T_y D) \subseteq L_c(y)$, while maximality of $\dim D$ forces $B_c L_c(y) \subseteq T_y D$. Together these two inclusions make $T_y D$ invariant under every regular $N_c$. We then apply conditions~(3)(b)--(d) to force $T_y D = V_y$, so $D$ is open in $X$. Ergodicity of $\Lambda$ (Lemma~\ref{lem:lambda-ergodic}) and a countable Lebesgue-decomposition argument then complete both Theorem~\ref{thm:criterion} and Theorem~\ref{thm:measures}.
\end{enumerate}

We proceed as follows. Section~\ref{sec:moduli} summarizes the real algebraic, stratified symplectic, and generic handle-pair properties of $\mathcal{X}(S,G)$, while Section~\ref{sec:twists} records the collar-twist signs, duality pairing, and local torus coordinates (routine foundational and local-chart verifications are collected in Appendix~\ref{app:foundations}). Section~\ref{sec:span} proves generic spanning of the twist spaces (Proposition~\ref{prop:span}), Section~\ref{sec:cartan} recovers all symmetric forms on a Cartan subalgebra (Lemma~\ref{lem:cartan-forms}), and Section~\ref{sec:algebra} establishes generic maximality of the twist algebra (Proposition~\ref{prop:max-algebra}) and its existential finiteness. We prove necessity and Lemma~\ref{lem:uniform-M} in Section~\ref{sec:necessity}, introduce the Ces\`aro averaging kernels and analytic-disk relations in Section~\ref{sec:averages} (with the singular-holonomy conjugation slice proved in Appendix~\ref{app:singular}), and prove Proposition~\ref{prop:positive-ac} together with Theorems~\ref{thm:criterion} and~\ref{thm:measures} in Section~\ref{sec:disks}. Section~\ref{sec:counterexample} constructs the genus-two $\mathrm{SU}(3)$ counterexample, and Section~\ref{sec:discussion} discusses open problems and conjectures.

\section{Compact moduli and the regular part}\label{sec:moduli}

In this section we summarize the real algebraic, stratified symplectic, and generic handle-pair properties of $\mathcal{X}(S,G)$ used throughout the proofs; routine verifications of the underlying semialgebraic, Lie-group, and local-slice facts are collected in Appendix~\ref{app:foundations}.

\subsection{Coordinates and components}

We embed $G$ faithfully into a unitary group, adjoining the adjoint representations on the simple factors and a faithful unitary realization of $A = G/[G,G]$ as extra diagonal blocks, and use real and imaginary matrix entries as real coordinates. In these coordinates, every closed subgroup of $G$ is real algebraic, and every Lie group homomorphism between compact matrix groups is semialgebraic (Appendix~\ref{app:real-alg}).

With standard generators $a_1, b_1, \ldots, a_g, b_g$ of $\pi$, the representation space is the compact real algebraic set
\[
\operatorname{Hom}(\pi, G)
= \Big\{ (a_1, b_1, \ldots, a_g, b_g) \in G^{2g} : \prod_{j=1}^g [a_j, b_j] = 1 \Big\},
\qquad [a, b] = a b a^{-1} b^{-1}.
\]
Finitely many conjugation-invariant real polynomials separate compact conjugation orbits and realize $\mathcal{X}(S, G) = \operatorname{Hom}(\pi, G)/G$ as a compact semialgebraic set in Euclidean space on which every mapping class acts by a polynomial map with polynomial inverse (Appendix~\ref{app:real-alg}). We use standard finite-dimensional semialgebraic geometry: projections, closures, and connected components remain semialgebraic, real dimension equals the dimension of the real Zariski closure and is preserved by semialgebraic homeomorphisms, and the image of a real analytic semialgebraic map on a connected open box has dimension equal to its maximum differential rank (Appendix~\ref{app:real-alg}). In particular, no analytic semialgebraic image of dimension strictly less than $\dim X$ can be real Zariski dense in $X$.

By Pickrell and Xia \cite[Appendix~A, Lemmas~(A.1)--(A.2) and Proposition~(A.3)]{PX} (with boundary condition $1$), writing the universal cover $\widetilde{G} = \mathbb{R}^d \times K$ with $K$ compact simply connected semisimple, the product of commutators of lifts of $(a_1,b_1,\ldots,a_g,b_g)$ to $\widetilde{G}$ is independent of the lifts, lies in the finite central kernel inside $K$, and indexes the connected components of $\mathcal{X}(S,G)$. Each fixed-product fiber is connected and preserved by $G$-conjugation and by orientation-preserving mapping classes. In every component $X$, we may specify the lifts of any first handle pair $(a_1, b_1)$ arbitrarily: Got\^o's commutator theorem \cite[Theorem]{Go} supplies the remaining required commutator in $K$ on the second handle $(a_2, b_2)$, remaining handles can be set to the identity, and central torus parameters vary freely. The same holds with the first two handles interchanged, using only $g \ge 2$.

\subsection{Volume and generic handle pairs}

For the smooth locus and symplectic structure on $X$, we use Goldman \cite[\S\S1.2--1.8]{G} and the Yang--Mills stratification results of Huebschmann \cite[Theorems~1.4, 1.7, and 2.3, Lemma~2.4]{H}. Each component $X$ corresponds to a principal $G$-bundle over $S$ admitting flat connections. On such a bundle, every central Yang--Mills connection is flat because its central curvature is a constant multiple of the area form while its central characteristic numbers vanish; hence holonomy identifies the moduli space of \cite{H} with $X$, and its strata correspond to connected pieces of stabilizer types. Since $G$ and $S$ are connected, the total space of the bundle is connected, and \cite[Theorems~1.4(2) and~1.7]{H} furnish a connected open dense top stratum $X^{\mathrm{top}}$ of finite symplectic volume, where the symplectic form is the cup-product pairing (equivalently, the integrated pairing on flat bundle-valued $1$-forms; see also Huebschmann \cite[\S4, Theorem~4.1]{HP}). Consequently $\mu$ has full support on $X$, and $\operatorname{Mod}(S)$ acts ergodically on $(X, \mu)$ by Pickrell and Xia \cite[Corollary~(0.2)]{PX}.

In every compact connected Lie group $G$, Haar-almost every pair $(a, b) \in G \times G$ generates a dense subgroup (Appendix~\ref{app:generic-pairs}). By handle freedom, every component $X$ contains a character with minimal centralizer $Z(G)$, and this open minimal-centralizer locus coincides with the connected dense top stratum $X^{\mathrm{top}}$ \cite[Theorem~1.4(2)]{H}. On $X^{\mathrm{top}}$, the commutator relation map $G^{2g} \to [G,G]$ is submersive, quotienting by $G/Z(G)$ yields a real analytic manifold with tangent space \eqref{eq:tangent-decomp} and $\dim V_i = (2g-2)\dim\mathfrak{g}_i$, and transverse affine slices provide local analytic semialgebraic charts and framed lifts (Appendix~\ref{app:generic-pairs}).

For any two oriented simple closed curves meeting once transversely, cutting off their one-holed torus places them as the first handle $(a_1, b_1)$ \cite[\S1.3.2 and \S1.3.3, Example~1]{FM}. On $X^{\mathrm{top}}$, the complementary handles have trivial common centralizer in $[\mathfrak{g},\mathfrak{g}]$ almost everywhere, making the projection to $(a_1, b_1) \in G \times G$ submersive almost everywhere before quotienting by $G$ (Appendix~\ref{app:generic-pairs}). Taking the countable intersection over all homotopy classes of simple closed curves and intersecting pairs, we conclude that for $\mu$-almost every $x \in X$, every nonseparating simple holonomy generates a maximal torus, every pair meeting once generates a dense subgroup of $G$, and any further countable list of conjugation-invariant Haar-generic conditions holds simultaneously.

\section{Twist maps and their differentials}\label{sec:twists}

\subsection{Signs and duality}

We represent tangent vectors to $\operatorname{Hom}(\pi, G)$ at $\rho$ by right logarithmic derivatives $u(\gamma) = \dot{\rho}(\gamma)\rho(\gamma)^{-1}$, which satisfy the $1$-cocycle rule
\[
u(\gamma\delta) = u(\gamma) + \operatorname{Ad}\rho(\gamma)\,u(\delta).
\]
For a coboundary $u(\gamma) = (1 - \operatorname{Ad}\rho(\gamma))Y$, the value $u(c)$ lies in $\operatorname{im}(1 - \operatorname{Ad}\rho(c)) = \mathfrak{k}_c^\perp$, so the projection $E_c u = P_c u(c)$ in \eqref{eq:twist-ops} descends to $V = H^1(S, \mathfrak{g}_{\operatorname{Ad}\rho})$. Changing the base path conjugates both $\rho(c)$ and $u(c)$ by a simultaneous isometry, while reversing the orientation of $c$ negates $E_c$ after identification.

To describe twist maps geometrically, we cut $S$ along an oriented nonseparating simple closed curve $c$. For any element $t$ in the centralizer of $\rho(c)$, we leave $\rho$ unchanged on the cut surface and alter the gluing along $c$ by $t$; in an HNN presentation with a single stable letter crossing the cut, this multiplies the holonomy of the stable letter by $t^{\pm 1}$ in the frame at the crossing. This preserves the surface relation and composes multiplicatively in a fixed frame; inserting $\rho(c)^{\pm 1}$ realizes the Dehn twist $T_c$ \cite[\S4.6, formula~(4.6) and Theorem~4.7]{GT}.

On a collar neighborhood of $c$ with positive transverse coordinate $s$ and curve coordinate $\theta$ ($ds \wedge d\theta > 0$), inserting $\exp(t X_0)$ on a positive-$s$ crossing (and its inverse on a negative-$s$ crossing) produces a cocycle represented in local parallel frames over the collar by the closed $\mathfrak{g}_{\operatorname{Ad}\rho}$-valued $1$-form $X_0 f(s)\,ds$, where $X_0 \in \mathfrak{k}_c$ defines a parallel section around $c$ and $f$ is supported in the interior of the collar with $\int f(s)\,ds = 1$. Pairing with any closed $\mathfrak{g}_{\operatorname{Ad}\rho}$-valued $1$-form $v$ and integrating over the collar gives
\begin{equation}\label{eq:duality}
\omega(B_c X_0, v) = \langle X_0, v(c) \rangle = \langle X_0, P_c v(c) \rangle,
\end{equation}
because closedness makes the paired period along $c$ independent of $s$. Reversing the twist sign replaces $T_c$ by $T_c^{-1}$, which leaves \eqref{eq:twist-powers} and all cyclic averages unchanged. Since twisting along $c$ preserves the holonomy of $c$, we have $E_c B_c = 0$, and $N_c = B_c E_c$ respects the blocks of \eqref{eq:tangent-decomp} while acting on $H \otimes \mathfrak{z}$ as a rank-one homological operator tensored with $1_{\mathfrak{z}}$.

\subsection{Local torus coordinates}

Fix a maximal torus $T \subset G$ with Lie algebra $\mathfrak{t}$. Near a character $x \in X^{\mathrm{top}}$ where $\rho(c)$ is regular, we can write $\rho(c) = k(y) a(y) k(y)^{-1}$ with $a(y) \in T$ analytically and semialgebraically, even when the group centralizer of $\rho(c)$ is disconnected (Appendix~\ref{app:torus-charts}). Combining this with the local framed lifts of Section~2.2, we define $F_c(y, t)$ for $y$ in the chart and $t \in T$ as the character obtained by twisting the cut representation at $y$ by $k(y) t k(y)^{-1}$. Because the gluing operation is a fixed group-word substitution, $F_c$ maps into invariant coordinates analytically and semialgebraically on the entire torus $T$, even when its value leaves the local chart. By construction,
\begin{equation}\label{eq:Fc-discrete}
T_c^{\pm n} y = F_c(y, a(y)^n)
\end{equation}
with fixed sign determined by the crossing convention. Whenever $F_c(y, t) \in X^{\mathrm{top}}$, differentiating in $t \in T$ spans the twist subspace $\operatorname{im} B_c$ at the output character, because the holonomy along $c$ stays fixed in the gluing frame.

Finally, on minor charts of the smooth relation space, the regular projector $P_c$ and the matrix entries of $N_c$ are rational functions of the representation coordinates (given explicitly by an adjugate-resolvent formula in Appendix~\ref{app:torus-charts}), with denominator vanishing precisely off the regular locus. Products and linear spans of the $N_c$ can therefore be detected by polynomial minors.

\section{Why simple twists span generically}\label{sec:span}

For any character $y$ in the top stratum, consider the subspace of $V_y$ spanned by all regular simple twist directions:
\begin{equation}\label{eq:Dy}
D_y = \sum_{c\ \mathrm{regular}} \operatorname{im} B_c(y),
\end{equation}
where $c$ ranges over nonseparating simple closed curves with regular holonomy at $y$. In this section we prove that $D_y = V_y$ almost everywhere. This step requires care: knowing that a discrete orbit is dense in $X$ does not by itself rule out a lower-dimensional smooth distribution preserved by $\operatorname{Mod}(S)$. We overcome this by showing that $D$ is invariant under the continuous torus-twist maps $F_c(\cdot, t)$ and then closing a finite semialgebraic composition of twist germs in the real Zariski topology.

\subsection{Transport of the distribution}

Let $\Omega$ be the locus in the top stratum where $\dim D_y$ attains its maximum. We claim that $\Omega$ is open and conull. Pick a point realizing the maximum dimension and finitely many regular curves witnessing it. Using the adjugate-coefficient numerator from Appendix~\ref{app:torus-charts} in place of $P_c$ (which vanishes identically at nonregular elements by diagonalization), we extend the twist-insertion maps analytically across nonregular holonomies on local framed charts. The nonvanishing of the relevant exterior power, together with regularity of the witnessing curves, then holds outside a proper analytic subset by connectedness of the top stratum \cite[Theorem~1.4(2)]{H}. On $\Omega$, these local spanning families assemble into a $\operatorname{Mod}(S)$-equivariant analytic subbundle $D \subseteq T\Omega$.

\begin{lemma}\label{lem:transport}
Suppose $y \in \Omega$ with $c$ regular there, and $F_c(y, t) \in \Omega$. Then the partial differential with the torus parameter held fixed takes $D_y$ into $D_{F_c(y, t)}$.
\end{lemma}

\begin{proof}
First assume that $a(y)$ generates a dense cyclic subgroup of $T$. Differentiate \eqref{eq:Fc-discrete}. The total differential on the left preserves $D$, and the second-variable term on the right takes values in the twist space at the output. Subtraction gives the assertion at $t=a(y)^n$. This subtraction is made before taking any limit, so no boundedness of the derivative of the power map is needed. Take a sequence of powers tending to $t$ and use continuity of the partial differential and of $D$ near the output. Finally, points satisfying the cyclic density assumption are dense in the open chart by Section~2.2. Approximation of $y$ by those points with $t$ held fixed proves the assertion.
\end{proof}

\subsection{Maximal rank of a finite composition}

\begin{proposition}\label{prop:span}
For almost every point of $X$, the simple twist spaces in \eqref{eq:Dy} span the whole tangent space.
\end{proposition}

\begin{proof}
Choose $x\in\Omega$ with dense full mapping class orbit and every nonseparating simple holonomy regular. Such points exist by Section~2 and ergodicity with full support, applied to a countable base of open sets. Compose any finite list of the maps $F_c$, starting at $x$, with independent parameters in small boxes about their identities. Include the constant map as the empty composition. At the origin all intermediate values are $x$, so we can arrange that the required charts exist and all intermediate values lie in $\Omega$. Lemma~\ref{lem:transport} and the parameter derivative assertion of Section~3.2 show inductively that the differential of each such composition takes values in $D$.

Use local analytic semialgebraic parameter coordinates on the tori. The real Zariski closure of the image of each germ in invariant coordinates is irreducible. If a product of two polynomials vanishes, the product of their analytic pullbacks vanishes on a connected box, forcing one pullback to vanish identically. Shrinking the box has no effect on this ideal. By semialgebraicity the dimension of this closure equals the maximum rank of the germ, which is bounded by the rank of $D$. Use of manifold rank here is justified also in a local slice before passing to invariant coordinates, since the quotient coordinate map from the slice is a semialgebraic homeomorphism onto its image.

Choose a finite composition giving the maximum such dimension, and denote its closure by $Y$. Append the twist about any nonseparating simple $c$ with a new independent torus parameter. This is possible for \textbf{each} $c$ since its holonomy is regular at $x$. The new closure contains $Y$ by setting the last parameter to the identity. It is irreducible and of no larger dimension. Hence it equals $Y$.

Let $p$ be a polynomial vanishing on $Y$. For $y$ in the image of the original sufficiently small box, $p(F_c(y,t))$ vanishes near the identity in $T$. It is analytic on the entire connected torus, including parameters whose outputs are outside the smooth charts, by the construction in invariant coordinates. Hence it vanishes for all $t$. In particular it vanishes at $t=a(y)$ and $a(y)^{-1}$. Since the discrete twist maps are polynomial, this gives
\[
T_c(Y)\subseteq Y,\qquad T_c^{-1}(Y)\subseteq Y.
\]
One may use the polynomial extensions on the Zariski closure of $X$, since all relations among the coordinates are preserved there. This argument allows a different shrinking of the initial box for each $c$.

Nonseparating twists generate the group \cite[Theorems~4.11 and~4.14]{FM}. Thus $Y$ contains the entire orbit of $x$, and hence $X$. This forces $\operatorname{rank}D=\dim X$ and proves the proposition.
\end{proof}

\section{Recovering every symmetric form on a Cartan subalgebra}\label{sec:cartan}

Knowing that the twist subspaces $\operatorname{im} B_c$ span $V_y$ does not by itself yield the full endomorphism algebra \eqref{eq:Amax}: each regular curve $c$ contributes only a single operator $N_c = B_c E_c$, regardless of the rank $\dim \mathfrak{k}_c$ of its twist space. To separate individual rank-one directions inside $\operatorname{im} B_c$, we will take scaled limits along twisting sequences $T_a^{\pm n}(b)$ for curves $a, b$ meeting once; in Section~\ref{sec:algebra}, we show that along subsequences with $\rho(a)^n \to t$,
\[
n^{-2} N_{a^n b} \longrightarrow B_a \big(P_{\rho(a)} P_{t\rho(b)} P_{\rho(a)}\big) E_a.
\]
The middle factor restricts on the Cartan subalgebra $\mathfrak{t}$ of $\rho(a)$ to the compressed projector $C_B(t) = P P_{tB}|_{\mathfrak{t}}$ with $B = \rho(b)$. The following Lie-theoretic lemma shows that differences of these operators span all symmetric endomorphisms of $\mathfrak{t}$ across every simple compact type (Figure~\ref{fig:root-walls}).

\begin{figure}[t!]
\centering
\includegraphics[width=0.86\textwidth]{figures/fig2_su3_root_walls.pdf}
\caption{Singular weights on the maximal torus $T = \{\operatorname{diag}(e^{i\theta_1}, e^{i\theta_2}, e^{-i(\theta_1+\theta_2)}) : \theta_1, \theta_2 \in [-\pi,\pi]\}$ of $\mathrm{SU}(3)$, plotting $\log_{10} \sum_{\alpha > 0} |1 - \chi_\alpha(t)|^{-2}$. In the quadratic expansion \eqref{eq:CB-expansion} of Lemma~\ref{lem:cartan-forms} for $C_{\exp(\epsilon Z)}(t)$ (at small $\epsilon$, regular $t$, and $\|Z_\alpha\| > 0$), approaching generic points $p_1, p_2, p_3$ on each of the three root walls $\chi_\alpha(t) = 1$ isolates the corresponding root square $\alpha \otimes \alpha$ via differences, spanning all symmetric forms on $\mathfrak{t}$.}
\label{fig:root-walls}
\end{figure}

\begin{lemma}\label{lem:cartan-forms}
Let $J$ be a compact connected Lie group with simple Lie algebra, let $T \subset J$ be a maximal torus with Lie algebra $\mathfrak{t}$, and let $P$ be the orthogonal projector onto $\mathfrak{t}$. For $x \in J$, let $P_x$ project orthogonally onto the fixed space of $\operatorname{Ad} x$. For Haar-almost every $B \in J$, the differences of the symmetric endomorphisms
\begin{equation}\label{eq:CB}
C_B(t) = P P_{tB}|_{\mathfrak{t}}, \qquad t \in T, \quad tB \text{ regular},
\end{equation}
span all symmetric endomorphisms of $\mathfrak{t}$.
\end{lemma}

\begin{proof}
Use the orthogonal decomposition into $\mathfrak{t}$ and the real root planes indexed by positive roots. Write $\alpha$ for the real angular differential of the root character $\chi_\alpha$, so $\chi_\alpha(\exp X)=\exp(i\alpha(X))$. Choose $Z$ with nonzero projection $Z_\alpha$ on each plane. Fix regular $t\in T$ and put $B=\exp(\epsilon Z)$. For small $\epsilon$ the fixed space of $\operatorname{Ad}(tB)$ is the graph over $\mathfrak{t}$ of an analytic linear map $L_\epsilon$ with $L_0=0$. This follows from the regular projector formula. Differentiating the fixed-vector identity yields
\begin{equation}\label{eq:L0-prime}
L'_0 X=(1-\operatorname{Ad}t)^{-1}\operatorname{Ad}(t)[Z,X], \qquad X\in\mathfrak{t},
\end{equation}
with inverse on the orthogonal complement of $\mathfrak{t}$. The compression of orthogonal projection to a graph is $(1+L_\epsilon^*L_\epsilon)^{-1}$, by solving the normal equation for closest point. In each plane $[Z_\alpha,X]$ is a quarter-turn of $Z_\alpha$ times $\alpha(X)$ up to sign. Rotation by $\chi_\alpha(t)$ minus the identity scales lengths by $|1-\chi_\alpha(t)|$. Thus, identifying forms with symmetric operators,
\begin{equation}\label{eq:CB-expansion}
C_{\exp(\epsilon Z)}(t)
  =1-\epsilon^2\sum_{\alpha>0}
       \frac{\|Z_\alpha\|^2\,\alpha\otimes\alpha}{|1-\chi_\alpha(t)|^2}
          +O_t(\epsilon^3).
\end{equation}

The functions $|1-\chi_\alpha|^{-2}$ on the regular torus are independent modulo constants. For rank at least two take a general point of the identity component of the kernel of the indicated character. No other positive root is proportional to this one in a reduced root system. Thus we can avoid the finitely many other kernels there. Approaching that point through the regular torus detects just the indicated coefficient of a putative constant combination. In rank one there is a single unbounded function.

Here is the root-system argument needed even when the two root lengths differ. In the connected Dynkin diagram, a tree after edge multiplicities are suppressed, take the simple roots on any path in order, $\beta_0,\ldots,\beta_k$. Each initial sum is a root. Indeed the coroot pairing of the preceding sum with the next simple coroot is strictly negative. All earlier terms except the immediate predecessor give zero, and the remaining term is a negative Cartan entry. The root-string property therefore allows addition of that next simple root. The entry can be $-1,-2$ or $-3$. Its precise size never enters, so the argument includes $B,C,F_4,G_2$ as well as the simply laced types.

The squares of the simple roots supply the diagonal forms. Induct on distance between two vertices. In the tensor square of the sum along their path, every term except
\[
\beta_0\otimes\beta_k+\beta_k\otimes\beta_0
\]
is a diagonal form or a mixed symmetric term of shorter distance. Subtracting gives the required term. The positive root squares therefore span the full symmetric space, in particular also in rank one.

If a linear functional annihilates all differences of the quadratic coefficients in \eqref{eq:CB-expansion}, independence modulo constants forces it to kill every root square. Hence finitely many of these differences give a basis. Take those finitely many parameters, with one common reference value, and then take a small nonzero $\epsilon$. The determinant of the actual differences divided column by column by $\epsilon^2$ tends to a nonzero number. This gives a witness. For these fixed parameters the determinant is rational in the adjoint matrix of $B$ by Section~3.2. Clearing its denominators gives a nonzero analytic function on the connected group, and the finitely many regularity conditions also hold off null sets. This proves the lemma.
\end{proof}

\section{The tangent endomorphism algebra}\label{sec:algebra}

We now combine Proposition~\ref{prop:span} and Lemma~\ref{lem:cartan-forms} to prove that the infinitesimal twist algebra equals $\mathcal{A}_{\max}$ on an open conull subset of $X$, and then show that this algebra condition can be detected by finitely many algebraic minors.

\subsection{Limits along simple curves and products}

\begin{proposition}\label{prop:max-algebra}
The algebra in \eqref{eq:Amax} is attained on a conull open subset of every component $X$.
\end{proposition}

\begin{proof}
\emph{Step 1: Limits along simple curves.} Choose a point as in Proposition~\ref{prop:span} satisfying the generic pair conditions of Section~2.2. In particular we may apply Lemma~\ref{lem:cartan-forms} in the Cartan of the first member of each ordered pair meeting once, separately in every simple adjoint factor. This is a conull condition by Fubini for Haar pairs. We also impose that for such a pair the inner product between their fixed Cartan subalgebras in each simple factor is nondegenerate. This holds generically, by taking two regular elements of the same torus as a witness and using the rational projector formula. There are countably many curves and based topological pair types to test.

Take two such oriented curves $a,b$ based at their intersection and write $A_0=\rho(a)$, $B_0=\rho(b)$. Running $b$ through an annular twist about $a$ inserts a power of $a$ at the sole crossing. Consequently $a^n b$ represents $T_a^{\pm n}(b)$ up to free homotopy, with sign depending on orientations. It is simple and nonseparating for every integer $n$. For positive $n$ the cocycle rule gives
\begin{equation}\label{eq:cocycle-limit}
n^{-1}u(a^n b)
  =n^{-1}\sum_{j=0}^{n-1}\operatorname{Ad}(A_0)^j u(a)
     +n^{-1}\operatorname{Ad}(A_0)^n u(b)
  \longrightarrow E_a u.
\end{equation}
Use any fixed linear representatives for cohomology. The first term converges by orthogonal diagonalization. Convergence is in operator norm by finite dimension.

Powers of $A_0$ are dense in the full maximal torus. For $t$ in it with $tB_0$ regular, take $n\to\infty$ along a sequence with $A_0^n\to t$. Equation~\eqref{eq:duality} gives
\[
\omega(N_c u,v)=\langle E_c u,E_c v\rangle .
\]
Hence by \eqref{eq:cocycle-limit}, writing $P_{A_0}=P_a$,
\begin{equation}\label{eq:N-limit}
n^{-2}N_{a^n b}\ \longrightarrow\
      B_a (P_{A_0}P_{tB_0}P_{A_0})E_a .
\end{equation}
The notation $P_{tB_0}$ refers to the fixed-space projector in the full Lie algebra, and $P_{A_0}P_{tB_0}P_{A_0}$ in \eqref{eq:N-limit} is viewed as an operator on $\mathfrak{k}_a=\mathfrak{t}_a$. The repeated projection on the left side of the inner product disappears by self-adjointness and idempotence. The operator algebra contains each limit as a finite dimensional linear subspace of $\operatorname{End}(V)$.

The maximal torus maps onto the product of the adjoint factor tori, since the differential on Cartans is onto. Vary just one adjoint torus parameter (keeping the other adjoint torus parameters fixed at $1$, so $tB_0$ stays regular since $B_0$ is regular) and subtract limits. Contributions of the other factors and of the center cancel. By \eqref{eq:CB}, in any one simple block the resulting operators include $B_a Q E_a$ for every symmetric operator $Q$ on its Cartan, supported in this block alone. In particular by taking rank-one forms we obtain
\begin{equation}\label{eq:rank-one}
v\longmapsto \omega(w,v)w,\qquad
w\in\operatorname{im}B_{a,i}\subset V_i,
\end{equation}
where $B_{a,i}$ denotes restriction to the $i$th Cartan.

\emph{Step 2: Connectivity and products.} We recall why the graph on nonseparating simple curves with edges for geometric intersection one is connected for every $g\ge2$. The disjointness complex of nonseparating curves is connected \cite[Theorem~4.4]{FM}. Replace each disjointness step by two intersection-one steps \cite[Lemma~4.5]{FM}. In detail, if cutting along the pair leaves a connected surface, join a bank of the first to one of the second by a proper arc. Cutting along this arc preserves connectedness since the two boundaries are distinct. A second disjoint arc can therefore join the remaining banks with endpoints chosen to match. If cutting along the pair disconnects, both pieces have one bank of each curve by nonseparation. Use one arc in each piece. In either case gluing gives a circle crossing each curve once. It is itself nonseparating by intersection. These arguments include genus two.

For two curves meeting once the pairing of their infinitesimal twist spaces is, on coefficients identified at the crossing, precisely the inner product times the local intersection sign. This follows by integrating the two collar forms of Section~3.1, with collars intersecting in a single box. Hence at our generic point the pairing between the Cartans of the two curves is nondegenerate, and each $B_{a,i}$ is injective. For any two nonzero vectors for one curve a partner curve meeting it once supplies a vector pairing nontrivially with both, since two proper hyperplanes cannot exhaust the partner space. Consecutive curves in the connected graph also have vectors pairing nontrivially. Thus the graph of all nonzero generating vectors in \eqref{eq:rank-one}, joined by nonzero symplectic pairing, is connected in each simple block.

Composition along a path from $w$ to $w'$ gives a nonzero multiple of $v\mapsto\omega(w',v)w$. The vectors span $V_i$ by Proposition~\ref{prop:span}. Since $\omega$ is nondegenerate there, the resulting operators span $\operatorname{End}(V_i)$, separately for each $i$. On subtracting the now available simple blocks from $N_c$, one gets the rank-one homological operators on $H$ tensored with the central identity. The same argument applies to them using the intersection-one graph and the curves in a symplectic basis. This proves \eqref{eq:Amax} at almost every point. Openness follows from witnessing the dimension by finitely many independent products on regular curves.
\end{proof}

\subsection{Algebraic characterization}\label{sec:alg-tests}

On the locus where every simple projection has trivial centralizer, the dimensions of the cohomology blocks in \eqref{eq:tangent-decomp} are fixed. Because the twist algebra always sits inside $\mathcal{A}_{\max}$, it equals $\mathcal{A}_{\max}$ if and only if it spans a subspace of dimension
\begin{equation}\label{eq:dim-Amax}
d_{\max} = \mathbf{1}_{\dim\mathfrak{z}>0}(2g)^2 + \sum_i \big((2g-2)\dim\mathfrak{g}_i\big)^2.
\end{equation}
By stabilization of nested spans, products of the regular generators $N_c$ of length at most $d_{\max}$ already suffice to witness this dimension. For any fixed finite collection of curves, requiring their holonomies to be regular and a $d_{\max} \times d_{\max}$ rank minor to be nonzero defines a Zariski open subset in each framed representation chart (Section~3.2). Taking the union over all finite collections of curves and all minor charts, Noetherianity on the fixed-rank cocycle charts implies that finitely many such Zariski open sets already cover the locus where \eqref{eq:Amax} holds. Hence failure of \eqref{eq:Amax} on the centralizer-free locus is semialgebraic, intrinsic, and $\operatorname{Mod}(S)$-invariant. Notice, however, that this Noetherian finiteness is purely existential and yields no explicit upper bound on the complexity of the witnessing curves (Open Question~\ref{q:effective}).

\section{Necessity and finite cyclic tests}\label{sec:necessity}

Because continuous functions cannot separate a set from its closure, ordinary density of $\Lambda x$ in $X$ immediately implies real Zariski density in $X$. In this section we prove the implication $(2) \Rightarrow (3)$ of Theorem~\ref{thm:criterion}: real Zariski density of $\Lambda x$ forces $x$ to satisfy all four pointwise tests.

We use one recurring dimension observation. Every measure-zero semialgebraic subset $Z \subseteq X$ has dimension strictly less than $\dim X$. To see why, recall that $X$ is the closure of the open dense top stratum $X^{\mathrm{top}}$; by the semialgebraic frontier inequality $\dim(\overline{M} \setminus M) < \dim M$ (or directly from the lower-dimensional Huebschmann strata \cite{H}), the complement $X \setminus X^{\mathrm{top}}$ has dimension strictly less than $\dim X$. Consequently, any full-dimensional semialgebraic subset of $X$ meets $X^{\mathrm{top}}$ in full dimension and therefore contains a nonempty open piece of $X^{\mathrm{top}}$ by semialgebraic cell decomposition, contradicting $\mu(Z) = 0$. No $\Lambda$-invariant measure-zero semialgebraic subset of $X$ can therefore contain a real Zariski dense orbit.

We apply this observation to conditions~(3)(a)--(c). Failure of the trivial-centralizer condition in a simple factor $J_i$ is semialgebraic (obtained by quantifying over nonidentity centralizing elements in $J_i$ and projecting), $\operatorname{Mod}(S)$-invariant, and $\mu$-null by Section~2.2, so real Zariski density rules it out. Similarly, failure of the maximal-algebra condition \eqref{eq:Amax} on the centralizer-free locus is $\operatorname{Mod}(S)$-invariant, semialgebraic by Section~\ref{sec:alg-tests}, and $\mu$-null by Proposition~\ref{prop:max-algebra}, so real Zariski density forces \eqref{eq:Amax}. If the image of $\rho$ in the abelian quotient $A = G/[G,G]$ is not dense, then some nontrivial multiplicative character $\chi \colon A \to S^1$ takes the value $1$ on every generator image $\rho(a_j), \rho(b_j)$. Expressing $\chi - 1$ via an integral Laurent monomial in our unitary coordinates for $A$ gives a proper $\operatorname{Mod}(S)$-invariant real algebraic constraint on $X$ (since the abelian torus parameters vary freely across $X$), again impossible for a real Zariski dense orbit.

To handle condition~(3)(d)---existence of a nonseparating simple closed curve $c$ with infinite cyclic orbit $\{T_c^n x_i : n \in \mathbb{Z}\}$ in each simple adjoint factor $J_i$---we must collapse a priori countable order conditions into a single real algebraic subset, since a countable union of proper algebraic sets can still be real Zariski dense. The next lemma provides a uniform torsion exponent $M$ depending only on the field of matrix entries of $\rho$.

\begin{lemma}\label{lem:uniform-M}
Fix a field $K \subset \mathbb{C}$ finitely generated over $\mathbb{Q}$ containing the matrix entries of the generator images in our chosen unitary representation, including the adjoint blocks. There exists a single positive integer $M$ such that for every simple closed curve $c$ and every simple factor $i$,
\begin{equation}\label{eq:uniform-M}
\{T_c^n x_i : n \in \mathbb{Z}\} \text{ is finite}
\quad\Longleftrightarrow\quad T_c^M x_i = x_i.
\end{equation}
\end{lemma}

\begin{proof}
Choose a transcendence basis of $K$ and let $d$ be the degree over the resulting rational function field over $\mathbb{Q}$. Let $n$ bound the relevant matrix sizes. A splitting field over $K$ of any one holonomy polynomial has degree at most $n!$. Thus any root of unity in that field has degree at most $d\,n!$ over $\mathbb{Q}$, since adjoining the independent variables does not change its degree. Take $M$ divisible by every integer whose Euler totient is at most $d\,n!$.

Diagonalize a holonomy in a unitary embedding of the projected group. Let $C$ be the closure of its cyclic subgroup in the diagonal torus. Every integer character trivial on $C^\circ$ takes a root-of-unity value on the holonomy, a monomial in its eigenvalues. By the choice of $M$ the $M$th power belongs to $C^\circ$, since such characters separate cosets of this connected subtorus. The entire $C$ acts by insertions at the given gluing, and its evaluation on the character is continuous. If the discrete orbit is finite, the image of the connected component is a point, giving the forward implication. The converse is immediate.
\end{proof}

We now complete the proof of necessity for the cyclic-motion test. For a fixed simple factor $J_i$ and the integer $M$ of Lemma~\ref{lem:uniform-M}, the condition
\[
T_c^M x_i = x_i \qquad \text{for every nonseparating simple closed curve } c
\]
cuts out a real algebraic subset of $X$ in our invariant coordinates (by pulling back the invariant character equations of $J_i$ along the adjoint projection), so by Noetherianity it is defined by finitely many curves. Because $\operatorname{Mod}(S)$ permutes the set of nonseparating simple closed curves, this common fixed locus is $\operatorname{Mod}(S)$-invariant. It also has $\mu$-measure zero: at almost every character $y \in X$, a fixed nonseparating curve $c$ has holonomy generating a maximal torus while the complementary handle projects densely into $J_i$ (Section~2.2). For such $y$, twisting along $c$ produces a nonzero tangent direction in $V_i$: a cocycle vanishing on the cut surface could be a coboundary only with primitive centralizing the complementary handle (hence zero in $\mathfrak{g}_i$), whereas the stable letter detects any nonzero insertion in $\mathfrak{k}_{c,i}$. Consequently, powers of $T_c^M$ cannot fix $y_i$, so the fixed locus has volume zero and cannot contain a real Zariski dense orbit. This completes necessity.

Notice that for a fixed finitely generated field $K$, Lemma~\ref{lem:uniform-M} reduces the cyclic-motion tests to finitely many algebraic equations, while the torus-density condition admits the usual character formulation on the generator tuple (which we leave as a multiplicative independence condition rather than an open condition).

\section{Compact averages of twist powers}\label{sec:averages}

We now turn to the sufficiency direction $(3) \Rightarrow (1)$ of Theorem~\ref{thm:criterion} and the measure classification of Theorem~\ref{thm:measures}. Our tool is the family of Ces\`aro probability kernels generated by the twist powers $T_c^{m_c} \in \Lambda$.

\subsection{Kernels}

For each nonseparating simple closed curve $c$, we define a Borel probability kernel $K_c$ on $X$ by the weak Ces\`aro limit
\begin{equation}\label{eq:kernel}
K_c(y, -) = \lim_{N \to \infty} \frac{1}{N} \sum_{j=0}^{N-1} \delta_{T_c^{j m_c} y}.
\end{equation}
In any gluing frame along $c$, $K_c(y, -)$ is the pushforward of Haar probability on the compact abelian subgroup $\overline{\langle \rho(c)^{m_c} \rangle}$, because Ces\`aro averages converge on every character of this compact abelian group by geometric summation and hence on all continuous functions by uniform approximation. Notice that no choice of global torus coordinates for the full gluing group is needed here: the cyclic subgroup $\langle \rho(c)^{m_c} \rangle$ is central in the centralizer of $\rho(c)$, and its closure remains so. Taking weak limits against continuous test functions yields Borel measurability of $y \mapsto K_c(y, -)$. By construction, $K_c$ preserves every probability measure invariant under $T_c^{m_c}$ and is supported inside the closure of the $\langle T_c^{m_c} \rangle$-orbit of $y$. We write $L_c(y) \subseteq \mathfrak{k}_c$ for the Lie algebra of $\overline{\langle \rho(c)^{m_c} \rangle}$; because $\overline{\langle \rho(c)^{m_c} \rangle}$ has finite index in $\overline{\langle \rho(c) \rangle}$, the Lie algebra $L_c(y)$ is independent of the positive exponent $m_c$.

\begin{lemma}\label{lem:lambda-ergodic}
The normalized symplectic volume $\mu$ is ergodic for $\Lambda$.
\end{lemma}

\begin{proof}
Let $E$ be an invariant measurable set modulo null sets and $\nu=\mathbf{1}_E\mu$. For each $c$, $\nu$ is invariant under $T_c^{m_c}$ and thus under the kernel \eqref{eq:kernel} by bounded convergence. Almost everywhere in volume the cyclic closure is connected by Section~2.2. There the kernel agrees with the average for exponent one, which is invariant under the single twist, by the limit formula. This proves that $\nu$ is invariant under every nonseparating twist. By generation and \cite[Corollary~(0.2)]{PX}, $\mu(E)$ is zero or one.
\end{proof}

\subsection{Families on which the conditions persist}

Let $\mathcal{P} \subseteq X$ denote the locus of characters satisfying all four parts of condition~(3) in Theorem~\ref{thm:criterion}. By Section~\ref{sec:alg-tests}, the countable family of torus characters on $A$, and the countable collection of fixed-point equations $T_c^n x_i = x_i$, the set $\mathcal{P}$ is Borel and $\operatorname{Mod}(S)$-invariant. Since $\mu$ is $\Lambda$-ergodic (Lemma~\ref{lem:lambda-ergodic}) and has full support, $\mu$-almost every point has a dense $\Lambda$-orbit; necessity (Section~\ref{sec:necessity}) therefore gives $\mu(\mathcal{P}) = 1$.

We need a persistence property for real analytic families into the top stratum: if a real analytic map from a connected open box into the top stratum sends at least one parameter to $\mathcal{P}$, then after shrinking around that parameter, Lebesgue-almost every parameter maps into $\mathcal{P}$. To see this, note that the trivial-centralizer condition in each $J_i$ is open by freeness of the compact conjugation action, while the maximal-algebra condition \eqref{eq:Amax} is open by finite rank witnesses. For each simple factor $J_i$, pick a curve $c$ whose cyclic orbit $\{T_c^n x_i\}$ is infinite at the chosen parameter in $\mathcal{P}$; for every integer $n \ge 1$, the identity $T_c^n y_i = y_i$ is an analytic equation in the box coordinates that fails at that parameter, so the union over all $n \ge 1$ is a countable union of null sets. The same argument applied to every nontrivial character of $A$ handles the abelian-density condition. Notice that the zero-dimensional box (a single point) is included trivially.

\subsection{Cyclic Lie algebras along analytic disks}

Fix a small connected real analytic embedded disk $D$ in the top stratum, equipped with real analytic framed lifts, and fix a nonseparating simple closed curve $c$. Unlike in Section~3.2, along an arbitrary disk $D$ the holonomy $\rho_y(c)$ need not be regular anywhere on $D$, so we stratify by the minimal dimension of $\mathfrak{k}_c(y)$ along $D$.

By the analytic rank test on $1 - \operatorname{Ad}\rho(c)$, $\dim \mathfrak{k}_c(y)$ attains its minimum along $D$ on a conull relatively open subset $D_0 \subseteq D$. As we verify in Appendix~\ref{app:singular} using a local singular-holonomy conjugation slice, $D_0$ is covered by countably many connected patches on each of which an analytic conjugation places $a(y) = \rho_y(c)$ inside a fixed maximal torus $T$ with constant fixed Lie space $\mathfrak{k}$. On a conull subset of each patch, the identity component of $\overline{\langle a(y) \rangle}$ is a fixed subtorus $T_0 \subseteq T$, the powered closure $\overline{\langle a(y)^{m_c} \rangle}$ is constant and gives fixed positive Haar mass to $T_0$, and differentiating all persistent torus-character relations along $D$ yields
\begin{equation}\label{eq:Ec-TD}
E_c(T_y D) \subseteq L_c(y)
\end{equation}
for smooth-almost every $y \in D$. Because this argument relies strictly on identities that hold identically on a patch, no continuity of $y \mapsto L_c(y)$ at exceptional parameters is required.

\section{From an individual character to a set of positive volume}\label{sec:disks}

We now show that from any individual character $x \in \mathcal{P}$, a finite sequence of Ces\`aro twist kernels produces a distribution with a nonzero absolutely continuous component relative to $\mu$. The proof is a dimension bootstrap on embedded analytic disks: starting from $\{x\}$, we choose a disk $D$ of maximal dimension carrying an absolutely continuous lower bound under a finite composition of kernels. Maximality of $\dim D$ prevents twisting by the subtorus $T_0$ from increasing dimension, forcing $B_c L_c(y) \subseteq T_y D$; combining this with \eqref{eq:Ec-TD} traps $T_y D$ as an $N_c$-invariant subspace for every regular $c$, and conditions~(3)(b)--(d) then force $T_y D = V_y$.

\begin{proposition}\label{prop:positive-ac}
For every $x \in \mathcal{P}$, there exists a finite sequence of kernels \eqref{eq:kernel} for which the resulting probability distribution starting from $x$ has a nonzero absolutely continuous part with respect to $\mu$.
\end{proposition}

\begin{proof}
Call a small analytic embedded disk in the top stratum available if it contains a point of $\mathcal{P}$ and the distribution of some such finite sequence dominates a positive constant times Lebesgue measure in disk coordinates. An open box with compact closure in a coordinate patch is enough. A single point counts with its unit mass. Thus $x$ is available for the empty sequence. Choose a disk of maximal available dimension, shrinking about a passing point so that the persistence observation holds. Denote it by $D$, and the distribution by $\eta$.

We claim that for every nonseparating simple $c$,
\begin{equation}\label{eq:Bc-Lc}
B_c L_c(y)\subseteq T_yD
\end{equation}
almost everywhere on the disk. On a patch of Section~8.3 the kernel contains with a fixed positive weight the average over the fixed subtorus $T_0$, in the analytic frame there, for almost every parameter. Write $F(y,t)$ for the gluing map on this subtorus. Near $t=1$ it is analytic into the top stratum, and its differential at $(y,1)$ has image $T_yD+B_c\operatorname{Lie}T_0$ in this frame. This includes the disk directions because $F(y,1)=y$.

If \eqref{eq:Bc-Lc} failed on a set of positive measure, we could choose a point $y$ there satisfying all the generic patch assertions and belonging to $\mathcal{P}$. The rank at $(y,1)$ would exceed $\dim D$. Take a small connected parameter box there, such that the rank is still greater than $\dim D$. By persistence almost every source point passes the tests on its image, since the central point does. Inside the box take a point of maximum rank whose image passes, possible since the maximum rank locus is open. Shrink again to a constant-rank chart. On this chart $\eta K_c$ dominates a positive multiple of the pushforward of smooth product measure, by the lower bound on $\eta$, the Haar weight and Fubini. In local constant-rank coordinates take a smaller product box. Integrating over the nonempty box in the fiber coordinates gives a positive lower bound for smooth measure on a larger-dimensional embedded image disk containing the chosen passing point. This contradicts maximality. Thus \eqref{eq:Bc-Lc} holds.

Choose one $y\in D$ passing the tests and satisfying \eqref{eq:Ec-TD} and \eqref{eq:Bc-Lc} simultaneously for all nonseparating simple curves. This uses countability. Write $W=T_yD$. Equations \eqref{eq:Ec-TD}--\eqref{eq:Bc-Lc} imply $N_c W\subseteq W$ for every regular $c$. By \eqref{eq:Amax}, $W$ contains each simple summand to which its projection is nonzero. Its central part is $H\otimes Z_0$ for some subspace $Z_0\subseteq\mathfrak{z}$, by applying matrix units on $H$.

In fact all simple projections are nonzero. Take the curve witnessing the infinite cyclic motion in one factor. The compact cyclic closure of the powered holonomy maps onto the corresponding powered closure in the factor and hence onto its Lie algebra under differentiation. Twist motion in this factor has nonzero differential in some such direction. To justify this last implication, hold the cut representation fixed. The compact cyclic closure centralizes the holonomy and is central in the centralizer of the original holonomy. The elements giving the original character form a closed subgroup. Indeed a conjugator giving equality centralizes the cut representation, hence commutes with the gluing parameters, so the equalities compose. More generally two parameters give equal characters exactly when they differ by this subgroup. Infinitesimally, a zero twist class is a coboundary whose primitive centralizes the cut representation. Exponentiating that primitive gives equality along the one-parameter group, as detailed below. Thus if all directions were ineffective the identity component would act trivially and the orbit would be finite. Equation~\eqref{eq:Bc-Lc} gives the required nonzero projection.

For the infinitesimal verification, take the stable letter with holonomy $b$ so the twisted value is $b\exp(tX_0)$. If this derivative is conjugation by $Y$ fixing the cut group, then $X_0=\operatorname{Ad}(b^{-1})Y-Y$. The element $Y$ commutes with $X_0$ because it centralizes the cut holonomy and $X_0$ belongs to the Lie algebra of the cyclic closure. Hence $\operatorname{Ad}(b^{-1})Y$ and $Y$ commute. We obtain $b^{-1}\exp(tY)b\exp(-tY)=\exp(tX_0)$ as required. The same argument applies in every projected group.

Finally identify the center Lie algebra with that of $A$. Choose simple curves in a symplectic homology basis. For each such curve, projection of \eqref{eq:Bc-Lc} gives the tensor of its nonzero Poincar\'e dual with every Lie direction of the corresponding unpowered cyclic closure $\overline{\langle\rho_{y,A}(c)\rangle}$ in $A$ (which shares the same Lie algebra as the powered closure by Section~8.1). Thus those Lie directions belong to $Z_0$. The product of these finitely many unpowered cyclic closures is a compact subgroup of $A$ containing the dense image $\rho_{y,A}(\pi)$ by condition~(3)(b) (equivalently, the product of the powered closures has finite index in the connected torus $A$ and hence equals $A$). It is all of $A$, so their Lie spaces span the full central Lie algebra. Consequently $W=V$. The available disk is open in the top stratum and the smooth density bound proves the proposition.
\end{proof}

\subsection{Completion of the proofs}

We now deduce Theorems~\ref{thm:criterion} and~\ref{thm:measures} from Proposition~\ref{prop:positive-ac} and Lemma~\ref{lem:lambda-ergodic}.

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
Necessity was proved in Section~\ref{sec:necessity}. Conversely, suppose $x \in \mathcal{P}$. The orbit closure $\overline{\Lambda x}$ is a closed subset of $X$ invariant under every twist power $T_c^{m_c}$ in \eqref{eq:twist-powers}, so every iterated kernel distribution starting at $x$ is supported inside $\overline{\Lambda x}$ by \eqref{eq:kernel}. By Proposition~\ref{prop:positive-ac}, $\overline{\Lambda x}$ therefore has strictly positive $\mu$-measure. Since $\mu$ is $\Lambda$-ergodic (Lemma~\ref{lem:lambda-ergodic}) and has full support on $X$, we conclude that $\overline{\Lambda x} = X$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:measures}]
Let $\sigma$ be any $\Lambda$-invariant Borel probability measure on $X$ giving full mass to the dense-orbit locus $\mathcal{P}$. Because $\mu$ is $\Lambda$-invariant, the Lebesgue decomposition of $\sigma$ relative to $\mu$ is preserved by $\Lambda$, and ergodicity of $\mu$ forces its absolutely continuous component to be a scalar multiple of $\mu$. If the singular part were nonzero, normalizing it would yield a $\Lambda$-invariant probability $\nu$ supported on a $\mu$-null Borel set $Z \subseteq \mathcal{P}$. For every finite word $K = K_{c_1} \cdots K_{c_r}$ of kernels \eqref{eq:kernel}, invariance of $\nu$ would give
\[
\int_X K(y, Z)\, d\nu(y) = \nu(Z) = 1.
\]
Since there are only countably many finite kernel words, there would exist a point $y \in \mathcal{P}$ such that $K(y, Z) = 1$ for every word $K$, contradicting Proposition~\ref{prop:positive-ac} because $\mu(Z) = 0$. Hence the singular part vanishes and $\sigma = \mu$.

Finally, let $\nu$ be any ergodic $\Lambda$-invariant Borel probability measure on $X$. Taking a countable basis of open sets and saturating every basic open set of positive $\nu$-measure shows that $\nu$-almost every point has its $\Lambda$-orbit dense in $\operatorname{supp}(\nu)$. If $\operatorname{supp}(\nu)$ is real Zariski dense in $X$, then continuity of real polynomials implies that $\nu$-almost every orbit is real Zariski dense in $X$; Theorem~\ref{thm:criterion} then places full $\nu$-mass on $\mathcal{P}$, forcing $\nu = \mu$ by the uniqueness just proved. Otherwise, $\operatorname{supp}(\nu)$ lies inside a proper real algebraic subset of $X$.
\end{proof}

\section{A dense image with a proper orbit closure}\label{sec:counterexample}

In this section we construct a representation $\rho \colon \pi_1(S_2) \to \mathrm{SU}(3)$ with dense image in $\mathrm{SU}(3)$ whose entire $\operatorname{Mod}(S_2)$-orbit is trapped inside a proper real algebraic subset of $\mathcal{X}(S_2, \mathrm{SU}(3))$, thereby refuting the expectation discussed in \cite[\S2.5]{GQ} and \cite[pp.~720--721]{BF}.

Realize the closed genus-two surface $S_2$ as a double cover of the $2$-sphere branched at six points (Figure~\ref{fig:su3-hyperelliptic}(a)). Its fundamental group $\pi_1(S_2)$ identifies with the index-two even subgroup of the orbifold reflection group
\[
\Delta = \langle q_1, \ldots, q_6 \mid q_j^2 = 1,\ q_1 \cdots q_6 = 1 \rangle,
\]
where each generator $q_j$ has odd parity. When we take the double cover of the six-punctured sphere sending every peripheral loop to the nonidentity element of $\mathbb{Z}/2\mathbb{Z}$ and fill the six punctures upstairs, we kill precisely the squares $q_j^2$ and obtain Euler characteristic $2\chi(S^2) - 6 = -2$ by Riemann--Hurwitz. The deck transformation acts on the even subgroup $\pi_1(S_2)$ up to inner automorphism by conjugating with an odd element; it is the hyperelliptic involution $\iota$, which lies in the center of $\operatorname{Mod}(S_2)$ \cite[\S3.4, discussion of the center]{FM}. Moreover, $\iota$ acts as $-\mathrm{id}$ on $H_1(S_2, \mathbb{Q})$, since averaging over an equivariant triangulation identifies the $\iota$-invariant rational cohomology with $H^1(S^2, \mathbb{Q}) = 0$.

\begin{figure}[t!]
\centering
\includegraphics[width=\textwidth]{figures/fig3_su3_hyperelliptic.pdf}
\caption{Geometric and cohomological mechanism of the genus-two $\mathrm{SU}(3)$ counterexample. (a) Extending $\rho \colon \pi_1(S_2) \to \mathrm{SU}(3)$ to $\Delta$ via six complex reflections $s_1, s_1, s_2, s_2, s_3, s_3$ (with $v_1, v_2$ at an irrational angle to $\pi$ and generic $v_3$ as in \eqref{eq:Y-entries}) yields dense image in $\mathrm{SU}(3)$ while confining the entire $\operatorname{Mod}(S_2)$-orbit to $\operatorname{Fix}(\iota)$. (b) Because $\iota$ is central and fixes every simple closed curve up to isotopy, $d\iota$ commutes with every $N_c$; at our irreducible character $[\rho]$, $d\iota$ splits the $16$-dimensional tangent space into $8 \oplus 8$ eigenspaces, obstructing $\mathcal{A}_{\max}$, whereas for $\mathrm{SU}(2)$ it acts trivially.}
\label{fig:su3-hyperelliptic}
\end{figure}

For any unit vector $v \in \mathbb{C}^3$, the complex reflection $s(v) = 2vv^* - I$ lies in $\mathrm{SU}(3)$ with eigenvalues $1, -1, -1$ and satisfies $s(v)^2 = I$. We define a homomorphism $\widetilde{\rho} \colon \Delta \to \mathrm{SU}(3)$ by mapping the six generators in order to
\[
s_1, s_1, s_2, s_2, s_3, s_3, \qquad s_j = s(v_j),
\]
which clearly respects the relations of $\Delta$, and we let $\rho = \widetilde{\rho}|_{\pi_1(S_2)}$ be its restriction to the even subgroup. Choose unit vectors $v_1, v_2$ in a real coordinate plane making an angle whose ratio to $\pi$ is irrational. Both $s_1$ and $s_2$ restrict to reflections in this plane while negating the third coordinate, so their product $s_1 s_2 \in \rho(\pi_1(S_2))$ generates a dense subgroup of a circle. In an orthonormal eigenbasis for $s_1 s_2$, a generator of its Lie algebra is $X_0 = i\operatorname{diag}(1, -1, 0)$. In this eigenbasis, we set
\[
v_3 = \big(1/\sqrt{2},\; 1/2,\; 1/2\big)^{\mathsf{t}}.
\]

Let $\mathfrak{h} \subseteq \mathfrak{su}(3)$ denote the Lie algebra of the closure $\overline{\rho(\pi_1(S_2))}$. Because the even subgroup is normal in $\Delta$, $\mathfrak{h}$ contains both $X_0$ and $Y = s_3 X_0 s_3^{-1}$. Writing $v_3 = (a, b, c)^{\mathsf{t}}$ and $D = \operatorname{diag}(1, -1, 0)$, we expand $s_3 D s_3 = (2v_3 v_3^* - I) D (2v_3 v_3^* - I)$ to obtain
\[
Y/i = D - 2(v_3 v_3^* D + D v_3 v_3^*) + 4(a^2 - b^2) v_3 v_3^*.
\]
Since $4(a^2 - b^2) = 4(1/2 - 1/4) = 1$, reading off the strictly upper-triangular entries yields
\begin{equation}\label{eq:Y-entries}
Y_{12} = \frac{i}{2\sqrt{2}}, \qquad
Y_{13} = -\frac{i}{2\sqrt{2}}, \qquad
Y_{23} = \frac{3i}{4}.
\end{equation}

We now show that $\mathfrak{h} = \mathfrak{su}(3)$. On the three orthogonal summands of $\mathfrak{su}(3)$---the diagonal subspace, the real $12$-root plane, and the off-block column space---the operator $(\operatorname{ad} X_0)^2$ acts with distinct eigenvalues $0$, $-4$, and $-1$, respectively. Polynomial interpolation in $(\operatorname{ad} X_0)^2$ therefore places both the nonzero $12$-root component and the nonzero off-block component of $Y$ from \eqref{eq:Y-entries} inside $\mathfrak{h}$. Together with $X_0$, the $12$-component and its bracket with $X_0$ span the full upper-left $\mathfrak{su}(2)$ block. The off-block matrices have the form
\[
U(z) = \begin{pmatrix} 0_{2\times 2} & z \\ -z^* & 0 \end{pmatrix}, \qquad z \in \mathbb{C}^2.
\]
Exponentiating the upper-left $\mathfrak{su}(2)$ gives an $\mathrm{SU}(2)$ subgroup of $\overline{\rho(\pi_1(S_2))}$ acting transitively on every sphere in $\mathbb{C}^2$; since $\mathfrak{h}$ is invariant under its adjoint action, $\mathfrak{h}$ contains $U(z)$ for every $z \in \mathbb{C}^2$. Taking the commutator $[U(e_1), U(ie_1)] = 2i\operatorname{diag}(1, 0, -1)$ recovers the remaining diagonal direction. Hence $\mathfrak{h} = \mathfrak{su}(3)$, and connectedness of $\mathrm{SU}(3)$ forces $\overline{\rho(\pi_1(S_2))} = \mathrm{SU}(3)$.

Because $\rho$ extends to $\Delta$, its character $[\rho]$ is fixed by the hyperelliptic involution $\iota$. Since $\iota$ is central in $\operatorname{Mod}(S_2)$, the entire mapping class group orbit $\operatorname{Mod}(S_2) \cdot [\rho]$ lies inside the closed fixed locus $\operatorname{Fix}(\iota) \subseteq \mathcal{X}(S_2, \mathrm{SU}(3))$. This fixed locus is proper: sending one homology generator to $\operatorname{diag}(e^{it}, e^{it}, e^{-2it})$ with $t/\pi$ irrational and all other generators to the identity defines a character that is not fixed by $\iota$, because $\iota$ acts as $-\mathrm{id}$ on $H_1(S_2)$ and inversion alters the conjugacy class of $\operatorname{diag}(e^{it}, e^{it}, e^{-2it})$. Since $\mathcal{X}(S_2, \mathrm{SU}(3))$ is connected \cite[Appendix~A]{PX}, the orbit closure of $[\rho]$ is a proper subset of its component despite $\rho$ having dense image.

Finally, Theorem~\ref{thm:criterion} pinpoints exactly which condition fails at $[\rho]$ (Figure~\ref{fig:su3-hyperelliptic}(b)). Because $\iota$ fixes every simple closed curve on $S_2$ up to isotopy and $N_c$ is unaffected by orientation reversal, the differential $d\iota$ commutes with every infinitesimal twist operator $N_c$. Yet $d\iota$ acts nontrivially on $V = H^1(S_2, \mathfrak{su}(3)_{\operatorname{Ad}\rho})$, splitting the $16$-dimensional tangent space into $8$-dimensional $+1$ and $-1$ eigenspaces (indeed, $V_+ \cong H^1(\Delta, \mathfrak{su}(3)_{\operatorname{Ad}\widetilde{\rho}})$ has dimension $6 \cdot 4 - 8 - 8 = 8$, since each complex reflection $s_j$ has a $4$-dimensional $(-1)$-eigenspace in $\mathfrak{su}(3)$) and trapping the twist algebra inside a proper block subalgebra of $\operatorname{End}(V)$. By contrast, in $\mathrm{SU}(2)$ every element is conjugate to its inverse, so $\iota$ acts trivially on $\mathcal{X}(S_2, \mathrm{SU}(2))$ and no such obstruction can arise.

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:criterion} and~\ref{thm:measures} settle Goldman's dense orbit problem for all compact connected Lie groups on closed oriented surfaces of genus $g \ge 2$ and establish a real-algebraic dichotomy for ergodic invariant measures. At the same time, our proof relies on two structural features---the presence of positive powers of all nonseparating Dehn twists in \eqref{eq:twist-powers}, and the compactness and closedness of $S$---while the genus-two $\mathrm{SU}(3)$ counterexample of Section~\ref{sec:counterexample} exposes a genuinely new higher-rank obstruction coming from the center of $\operatorname{Mod}(S_2)$. We close with two conjectures and three open questions motivated by our results.

\begin{conjecture}[Sufficiency of dense image for $g \ge 3$]\label{conj:g3}
Let $S$ be a closed oriented surface of genus $g \ge 3$, and let $G$ be a compact connected Lie group. If a representation $\rho \colon \pi_1(S) \to G$ has dense image in $G$, then its orbit $\operatorname{Mod}(S) \cdot [\rho]$ (and hence $\Lambda \cdot [\rho]$ for every subgroup $\Lambda$ satisfying \eqref{eq:twist-powers}) is dense in its connected component of $\mathcal{X}(S, G)$.
\end{conjecture}

The genus-two counterexample in Section~\ref{sec:counterexample} depends critically on the fact that the hyperelliptic involution $\iota$ is central in $\operatorname{Mod}(S_2)$, which forces the proper subvariety $\operatorname{Fix}(\iota)$ to be $\operatorname{Mod}(S_2)$-invariant and forces $d\iota$ to commute with every operator $N_c$. For every genus $g \ge 3$, the mapping class group $\operatorname{Mod}(S_g)$ has trivial center \cite[\S3.4]{FM}, removing all central-involution obstructions. By Theorem~\ref{thm:criterion}, proving Conjecture~\ref{conj:g3} reduces to ruling out two concrete higher-rank pathologies for dense-image representations at $g \ge 3$: a proper invariant block decomposition for the twist algebra generated by $\{N_c\}$, or a representation whose image is dense in a simple factor $J_i$ yet produces finite cyclic twist orbits along every nonseparating simple closed curve. At genus $g = 2$, it is likewise natural to ask whether the fixed loci $\operatorname{Fix}(\tau \circ \iota)$, as $\tau$ ranges over finite-order outer automorphisms of $G$ (with $\tau = \mathrm{id}$ giving $\operatorname{Fix}(\iota)$), are the sole obstructions to orbit density among dense-image representations.

\begin{conjecture}[Semialgebraic orbit closures and ergodic measure rigidity]\label{conj:semialgebraic}
Let $S$ be a closed oriented surface of genus $g \ge 2$, let $G$ be a compact connected Lie group, and let $\Lambda \le \operatorname{Mod}(S)$ satisfy \eqref{eq:twist-powers}. Then for every $x \in \mathcal{X}(S,G)$, the orbit closure $\overline{\Lambda x}$ is a semialgebraic subset of $\mathcal{X}(S,G)$, and every ergodic $\Lambda$-invariant Borel probability measure on $\mathcal{X}(S,G)$ is a smooth volume measure on the top stratum of a $\Lambda$-invariant semialgebraic subset.
\end{conjecture}

Theorem~\ref{thm:measures} already establishes the top level of this Ratner-type hierarchy: any ergodic $\Lambda$-invariant probability that fails to be trapped inside a proper real algebraic subset must equal normalized symplectic volume $\mu$. Proving Conjecture~\ref{conj:semialgebraic} would require applying an analogous infinitesimal-twist and disk-averaging analysis inductively inside proper $\Lambda$-invariant real algebraic subvarieties (such as $\operatorname{Fix}(\iota)$ in Section~\ref{sec:counterexample} or subvarieties induced by closed subgroups $H \subsetneq G$), where the ambient symplectic structure need no longer be nondegenerate on the entire tangent space of the subvariety.

\begin{question}[Effective curve complexity in the algebra and motion conditions]\label{q:effective}
In Section~\ref{sec:alg-tests} and Lemma~\ref{lem:uniform-M}, Noetherianity yields a finite family of nonseparating simple closed curves testing maximality of the twist algebra \eqref{eq:Amax} and (for fixed matrix field $K$) infinite cyclic twist motion. Can one produce an explicit upper bound on the geometric intersection number or word length of a universal witnessing curve family as a function of $g$ and $G$?
\end{question}

An effective bound on curve complexity would turn Theorem~\ref{thm:criterion} into a finite algorithm for deciding orbit density of an explicitly given algebraic representation $\rho \colon \pi_1(S) \to G$.

\begin{question}[Bordered surfaces and $\operatorname{Out}(F_r)$]\label{q:bordered}
Do the equivalence of ordinary and real Zariski density, the infinitesimal twist algebra criterion, and the measure dichotomy of Theorems~\ref{thm:criterion}--\ref{thm:measures} extend to relative character varieties of compact oriented surfaces with nonempty boundary (with fixed boundary conjugacy classes) for all compact connected Lie groups $G$, and to the action of $\operatorname{Out}(F_r)$ on $\operatorname{Hom}(F_r, G)$ for $r \ge 3$ \cite[Conjecture~2.6]{GQ}?
\end{question}

For $G = \mathrm{SU}(2)$, Salehi Golsefidy and Tamam \cite{SGT} have resolved the relative character-variety orbit-closure problem across all punctured surfaces (including $n$-holed spheres with $n \ge 4$, answering the punctured-sphere question noted beneath Problem~2.7 in \cite{GQ}), while Pickrell and Xia \cite{PX03} and Goldman, Lawton, and Xia \cite{GLX} established ergodicity for bordered surfaces. Extending our disk-averaging and root-wall arguments to relative character varieties requires handling boundary conjugacy constraints (which restrict the available nonseparating curves and can produce lower-dimensional exceptional loci) as well as the absence of closed-surface Poincar\'e duality for $\operatorname{Out}(F_r)$.

\begin{question}[Torelli group and twist-free subgroups]\label{q:torelli}
For a compact connected semisimple Lie group $G$ and $g \ge 2$, do Theorems~\ref{thm:criterion} and~\ref{thm:measures} hold when $\Lambda$ is replaced by the Torelli group $\mathcal{I}(S)$?
\end{question}

Unlike finite-index subgroups, the Torelli group $\mathcal{I}(S)$ contains no nonseparating Dehn twists, so condition~\eqref{eq:twist-powers} fails completely (and for abelian $G = \mathbb{T}^n$, $\mathcal{I}(S)$ acts trivially \cite[Proposition~2.8]{BF}). Yet for compact connected semisimple $G$, the Torelli group acts ergodically (see the discussion in \cite[\S1.1]{BF}), and it is generated by separating twists (for $g = 2$) and bounding-pair maps (for $g \ge 3$). Determining whether separating twists and bounding-pair averages still force unique ergodicity on a Zariski-open locus (in contrast with single pseudo-Anosov or hyperbolic mapping classes, where KAM obstructions to ergodicity already appear on the once-punctured torus \cite[\S2.6, Problem~2.8]{GQ}) remains open.

\appendix

\section{Foundational verifications and local charts}\label{app:foundations}

This appendix collects the routine real algebraic, Lie-theoretic, and local-chart verifications summarized in Sections~\ref{sec:moduli} and~\ref{sec:twists}.

\subsection{Real algebraicity, invariant coordinates, and semialgebraic dimension}\label{app:real-alg}

Embed $G$ faithfully into a unitary group, adjoining the adjoint representations on the simple factors and a faithful unitary realization of $A = G/[G,G]$, with real and imaginary matrix entries as real coordinates. Every closed subgroup $H \le G$ is real algebraic: by Stone--Weierstrass, real polynomials in matrix entries are uniformly dense in continuous real functions on a unitary group; to separate a coset from $H$, we approximate a continuous separating function by a polynomial and average over right translations by $H$. Averaging preserves polynomiality and yields a polynomial constant on $H$ distinguishing the coset, and Noetherianity provides finitely many defining equations. Applying this to graphs shows that Lie group homomorphisms between compact matrix groups are semialgebraic.

By the same Haar averaging argument, conjugation-invariant real polynomials separate compact conjugation orbits. On the ambient real matrix space, pick finitely many homogeneous positive-degree invariants generating the ideal of all positive-degree homogeneous invariants; averaging coefficients in any homogeneous expression for another invariant and inducting on degree shows that these generate the full invariant algebra. Restriction yields finitely many invariant coordinates on $\operatorname{Hom}(\pi, G)$ because averaging lifts invariants from the quotient coordinate ring, realizing $\mathcal{X}(S, G) = \operatorname{Hom}(\pi, G)/G$ as a compact semialgebraic set by compactness. Since matrix inversion is conjugate transpose, word substitution is polynomial, so mapping classes act by polynomial maps with polynomial inverses.

In finite-dimensional real semialgebraic geometry, projections, closures, and connected components of semialgebraic sets remain semialgebraic, real dimension is preserved by semialgebraic homeomorphism and equals the dimension of the real Zariski closure, and the image of a real analytic semialgebraic map on a connected open box has dimension equal to its maximum differential rank on that box. This follows either by stratifying the domain into constant-rank pieces and applying the rank theorem, or algebraically because analytic semialgebraic coordinate functions on a connected open box are algebraic over the rational function field in the parameters, so the dimension of their Zariski closure is the transcendence degree, which in characteristic zero equals the generic Jacobian rank.

\subsection{Dense-generating pairs, submersivity, and local slices}\label{app:generic-pairs}

To see that every compact connected Lie group $G$ admits dense-generating pairs and that Haar-almost every pair generates a dense subgroup, fix a maximal torus $T \subset G$ with Lie algebra $\mathfrak{t}$. Conjugating a regular vector in $\mathfrak{t}$ in a direction with nonzero components on every real root plane yields a vector with nonzero projection on each root plane. Bracketing with an element of $\mathfrak{t}$ taking distinct nonzero squared values on the positive roots separates the root planes, and each root plane is generated under $\operatorname{ad}(\mathfrak{t})$ by any nonzero vector in it. Hence the two conjugate tori generate a dense subgroup, and choosing one topological generator in each gives a dense-generating pair. For a Haar-random pair $(a, b) \in G \times G$, $a$ generates a maximal torus outside a null set by the torus character criterion and the Weyl integration formula, while independently $b$ generates a generic conjugate torus; failure of any of the finitely many nonvanishing conditions cuts out a proper real analytic subset of the conjugator.

On the open minimal-centralizer locus (which coincides with the dense top stratum $X^{\mathrm{top}}$ by \cite[Theorem~1.4(2)]{H}, since any other connected piece would miss the dense stratum), the commutator relation map $G^{2g} \to [G,G]$ is submersive. Differentiating a single commutator $k = [a, b]$ with respect to right logarithmic velocities $U, V \in \mathfrak{g}$ gives
\[
d[a, b](U, V) = \big(1 - \operatorname{Ad}(aba^{-1})\big)U + \big(\operatorname{Ad} a - \operatorname{Ad} k\big)V.
\]
Any vector in $[\mathfrak{g}, \mathfrak{g}]$ annihilating this differential is fixed by $aba^{-1}$ and $ka^{-1}$, hence by their quotient $b^{-1}a^{-1}$, and therefore by $a$ and $b$. Applying this step successively across $\prod_{j=1}^g [a_j, b_j]$ shows that any annihilator in $[\mathfrak{g}, \mathfrak{g}]$ is fixed by all generators and thus vanishes on the minimal-centralizer locus. Quotienting by $G/Z(G)$ yields a real analytic manifold with tangent space \eqref{eq:tangent-decomp}, where Poincar\'e duality and the Euler characteristic give $\dim V_i = (2g-2)\dim \mathfrak{g}_i$.

Local analytic coordinates and framed lifts on $X^{\mathrm{top}}$ can be chosen semialgebraically: around a representative $\rho$ in the smooth relation manifold, take a transverse affine slice to the $G$-orbit and restrict to a small coordinate ball. By the inverse function theorem, conjugation gives a local analytic product with $G/Z(G)$, with compactness and freeness ruling out further identifications after shrinking; local inverse graphs are semialgebraic by projection.

For two oriented simple closed curves meeting once transversely placed as the first handle $(a_1, b_1)$, the positive-semidefinite operator
\[
\sum_{j=2}^g \Big((1 - \operatorname{Ad} a_j)^*(1 - \operatorname{Ad} a_j) + (1 - \operatorname{Ad} b_j)^*(1 - \operatorname{Ad} b_j)\Big)
\]
on $[\mathfrak{g}, \mathfrak{g}]$ has an analytic determinant descending to the connected top stratum \cite[Theorem~1.4(2)]{H} and positive at the second-handle construction of Section~2.1. Hence the complementary handles have trivial common centralizer in $[\mathfrak{g}, \mathfrak{g}]$ almost everywhere, so the commutator differential calculation makes the projection to $(a_1, b_1) \in G \times G$ submersive almost everywhere before quotienting by $G$. In local product charts, any conjugation-invariant Haar-null condition on pairs or single elements therefore pulls back to a null set of characters.

\subsection{Local torus charts and rational projectors}\label{app:torus-charts}

At any regular element $a \in T$, the Lie centralizer is the Cartan subalgebra $\mathfrak{t}$ even when the group centralizer is disconnected, and the conjugation map
\[
G/T \times T \longrightarrow G, \qquad (kT, a) \longmapsto k a k^{-1},
\]
has invertible differential because $1 - \operatorname{Ad} a$ is invertible on $\mathfrak{t}^\perp$. Choosing a transverse analytic semialgebraic slice in $G$ representing $G/T$ near the initial conjugator and taking the inverse graph on small coordinate balls gives analytic semialgebraic maps $(k(y), a(y))$; disconnected group centralizers merely require fixing a local branch.

For the rationality of $N_c$ on minor charts of the smooth relation space, let $l = \operatorname{rank} G$. Orthogonal diagonalization expresses the regular projector $P_c$ as the ratio of the $z^{l-1}$ coefficient of $\operatorname{adj}((1+z)I - \operatorname{Ad}\rho(c))$ to the $z^l$ coefficient of $\det((1+z)I - \operatorname{Ad}\rho(c))$, obtained by multiplying the resolvent by $z$ and letting $z \to 0$. The denominator vanishes precisely off the regular locus. Linear elimination in the cocycle equations modulo coboundaries yields rational bases for the cohomology blocks \eqref{eq:tangent-decomp} on minor charts, and the signed-insertion formula computes $B_c$ via finite sums of adjoint transports, making the entries of $N_c$ rational in matrix coordinates.

\section{Singular holonomies along analytic disks}\label{app:singular}

We justify the patchwise conjugation and tangent inclusion \eqref{eq:Ec-TD} of Section~8.3 for an arbitrary connected real analytic embedded disk $D \subseteq X^{\mathrm{top}}$ with analytic lifts and a nonseparating simple closed curve $c$.

Let $D_0 \subseteq D$ be the conull relatively open subset where $\dim \ker(1 - \operatorname{Ad}\rho_y(c))$ attains its minimum along $D$, and cover $D_0$ by countably many small connected coordinate patches. At an initial point of a patch with holonomy $a_*$, write $\mathfrak{k} = \ker(1 - \operatorname{Ad} a_*)$. The map
\[
(U, V) \longmapsto \exp(U)\, a_* \exp(V) \exp(-U),
\qquad U \in \mathfrak{k}^\perp, \quad V \in \mathfrak{k},
\]
has invertible differential at $(0, 0)$. In these coordinates, the middle element $a_* \exp(V)$ preserves both $\mathfrak{k}$ and $\mathfrak{k}^\perp$ under the adjoint action and fixes no nonzero vector of $\mathfrak{k}^\perp$ nearby. Constancy of $\dim \ker(1 - \operatorname{Ad}\rho_y(c))$ along the patch forces $a_* \exp(V)$ to fix $\mathfrak{k}$ pointwise, so $V$ lies in the center of $\mathfrak{k}$ by the local logarithm. Hence an analytic conjugation places $a(y) = \rho_y(c)$ inside a single maximal torus $T$ containing $a_*$ with constant fixed Lie space $\mathfrak{k}$ throughout the patch.

On each patch, for every character $\chi$ of $T$ and every root of unity $\zeta$, the equation $\chi(a(y)) = \zeta$ either holds identically on the patch or holds only on a null set. Discarding the countable union of these null sets, the connected identity component of $\overline{\langle a(y) \rangle}$ is a fixed subtorus $T_0 \subseteq T$ (the common kernel of all characters taking torsion values identically on the patch). Likewise, the powered cyclic closure $\overline{\langle a(y)^{m_c} \rangle}$ is constant on this conull set, being cut out by the characters taking value $1$ on $a(y)^{m_c}$, so its Haar probability assigns a fixed positive mass to $T_0$.

Finally, in this conjugated frame, differentiating $a(y)$ along $u \in T_y D$ gives logarithmic derivative $P_c u(c)$: the derivative $\dot{a} a^{-1}$ lies in the center of $\mathfrak{k}$ inside the fixed Cartan $\mathfrak{t} \subseteq \mathfrak{k}$ (so $P_c(\dot{a} a^{-1}) = \dot{a} a^{-1}$), while differentiating the conjugator adds a vector in $\operatorname{im}(1 - \operatorname{Ad}\rho(c))$, which $P_c$ kills. Differentiating every persistent character equation $\chi(a(y)) = \zeta$ therefore yields $E_c(T_y D) \subseteq L_c(y)$ almost everywhere on $D$, establishing \eqref{eq:Ec-TD}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}